\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage{booktabs,longtable,array,calc}
\usepackage{xcolor,hyperref}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=black}
\newcommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{Best volume approximation of arbitrary convex bodies\\[5pt]{\large Affine surface area without a smoothness hypothesis}}
\author{\href{https://orcid.org/0009-0007-3220-6520}{Jiarui Zhang}}
\date{January 2027}
\hypersetup{pdfauthor={Jiarui Zhang},pdftitle={Best volume approximation of arbitrary convex bodies},colorlinks=true,urlcolor=teal,citecolor=teal,linkcolor=black}
\begin{document}
\maketitle
\begin{abstract}
For an arbitrary convex body in \(\mathbb R^{d+1}\) we study the least weighted
volume lost by an inscribed polytope with at most \(N\) vertices and the least
excess for a circumscribed polytope with at most \(N\) facets. We give an
argument for both normalized limits with positive continuous weights. The
main case is a nonsmooth body of positive affine surface area in ambient
dimension at least three. A small auxiliary budget bounds the radial error
uniformly. This excludes long affine segments in regions of positive
curvature and prevents double counting of active labels. Regularizing the
local quadratic forms in the upper bound also accommodates deficient rank.
\end{abstract}

\section*{1 The two volume problems}\label{the-two-volume-problems}

Throughout the paper \(d\ge1\) is fixed. A convex body is a compact convex set with nonempty interior. Let \(\psi:\mathbb R^{d+1}\to(0,\infty)\) be continuous and let \(V_\psi(E)=\int_E\psi(x)\,dx\). Define

\[
\begin{aligned}
 e_N^{\mathrm{in}}(K)&=\inf_{P\subset K,\ f_0(P)\le N}V_\psi(K\setminus P),\\
 e_N^{\mathrm{out}}(K)&=\inf_{K\subset P,\ f_d(P)\le N}V_\psi(P\setminus K).
\end{aligned}
\tag{1}
\]

The competitors are full-dimensional convex polytopes. Here \(f_0\) counts vertices and \(f_d\) counts facets. We use generalized Gaussian curvature \(\kappa_K\) at points of second differentiability of \(\partial K\), and put it equal to zero on the exceptional set of surface measure zero. Set

\[
\alpha=\frac d{d+2},\qquad
 \mathcal{A}_\psi(K)=
 \int_{\partial K}\psi(x)^{\alpha}\,
      \kappa_K(x)^{1/(d+2)}\,d\mathcal{H}^d(x).
\tag{2}
\]

\textbf{Theorem 1.} For every convex body \(K\subset\mathbb R^{d+1}\),

\[
\begin{aligned}
 \lim_{N\to\infty}N^{2/d}e_N^{\mathrm{in}}(K)
  &=\tfrac12\operatorname{del}_d\,\mathcal{A}_\psi(K)^{1/\alpha},\\
 \lim_{N\to\infty}N^{2/d}e_N^{\mathrm{out}}(K)
  &=\tfrac12\operatorname{div}_d\,\mathcal{A}_\psi(K)^{1/\alpha}.
\end{aligned}
\tag{3}
\]

The constants are the classical Delone and Dirichlet--Voronoi constants, with their normalizations specified below.

For \(\psi=1\) the first formula gives the conjecture recorded by Prochno, Schütt and Werner in the paragraph following \href{https://arxiv.org/pdf/2111.07306\#page=6}{(3.7), p. 6}, referring to their \href{https://arxiv.org/pdf/2111.07306\#page=5}{Theorem 3.2}. For positive affine surface area it gives the ratio asymptotic. For zero affine surface area it gives \(o(N^{-2/d})\). In that case the ratio to the displayed leading term is undefined. A right circular cylinder in \(\mathbb R^3\), for instance, has zero Gaussian curvature almost everywhere yet no finite inscribed polytope of equal volume.

The classical formula in the positive-curvature case is due to McClure and Vitale in the plane and to Gruber in higher dimensions. Böröczky removed the strict curvature condition for bodies with \(C^2\) boundary. See \href{https://users.renyi.hu/~carlos/ober2006.pdf\#page=3}{Böröczky\textquotesingle s survey, p. 3, (4)} and \href{https://arxiv.org/pdf/1905.08862\#page=28}{Besau, Hoehner and Kur, Theorem 20} for the weighted smooth statement. We use the known unit-ball result only to identify the names of two universal constants. The proof with the definitions of Section 2 is independent of every smooth-body approximation formula.

For an arbitrary planar convex disc with constant density, Ludwig's
\href{https://dmg.tuwien.ac.at/ludwig/alength.pdf\#page=12}{Theorems 4 and 5}
already give the two constants and the corresponding optimal distributions.
In all dimensions the zero-affine-surface-area case of the inner formula
follows from \href{https://arxiv.org/pdf/2111.07306\#page=7}{Prochno, Sch\"utt and Werner, Corollary 3.5}:
bound the weighted loss by \(\max_K\psi\) times the unweighted loss.
We include these cases for a uniform statement.

We choose blocks of width \(\ell\) so that \(\ell N^{1/d}\) grows slowly enough to give a Taylor remainder \(o(N^{-2/d})\). Excluding long affine segments then lets us count a vertex only once, however small its barycentric weight.

\section*{2 Two models on a parallelepiped}\label{two-models-on-a-parallelepiped}

Let \(q(t)=|t|^2/2\) in \(\mathbb R^d\). For a finite nonempty list \(B\) of sites set

\[
\begin{aligned}
 D_B^{\mathrm{out}}(t)&=\tfrac12\min_{b\in B}|b-t|^2,\\
 D_B^{\mathrm{in}}(t)&=\tfrac12\min_{\theta}\sum_{b\in B}\theta_b|b-t|^2,\\
 &\quad\theta_b\ge0,\quad\sum_b\theta_b=1,\quad\sum_b\theta_b b=t .
\end{aligned}
\tag{4}
\]

The constrained minimum is \(+\infty\) when there is no such combination. The first expression is the gap below \(q\) of its tangent envelope at the sites. The second is the gap above \(q\) of the lower hull of \((b,q(b))\). It is also half the squared-error cost of dual quantization. Compare \href{https://arxiv.org/pdf/1012.3441\#page=5}{Pagès and Wilbertz, Theorem 2}. These identities follow by expanding the squares and require no choice of a triangulation.

In statements valid for both models suppress the superscript. Write \(I=[0,1]^d\), use \(|J|\) for Lebesgue volume and put

\[
Z=\inf_{m\ge1} m^{2/d}\inf_{1\le\#B\le m}\int_I D_B(t)\,dt .
\tag{5}
\]

Sites in (5) may lie anywhere in \(\mathbb R^d\). The constant is positive by the nearest-site lower bound. Indeed, balls of radius \(c_dm^{-1/d}\) about \(m\) sites leave at least half the cube uncovered for sufficiently small \(c_d\). Finiteness follows by using the vertices of the cube.

\textbf{Lemma 2.} On each full-dimensional parallelepiped \(J\) and for every finite list with at most \(m\) sites,

\[
\int_J D_B\ge Z |J|^{1+2/d}m^{-2/d}.
\tag{6}
\]

For each \(\varepsilon>0\) the reverse bound with factor \(1+\varepsilon\) can be attained for all sufficiently large \(m\). For a translated and scaled unit cube transformed by a matrix from a fixed compact subset of the invertible matrices, this assertion is uniform. At every target one may use only sites within \(C_\varepsilon (|J|/m)^{1/d}\) in attaining the integral estimate, with the constant also depending on the compact set.

\textbf{Proof.} Translate a copy of the list to each tile in a translation tiling by \(J\). A cube of side \(T\) meets \(T^d/|J|+O_J(T^{d-1})\) tiles. Use the union of their lists on that cube. Both errors decrease weakly upon adding sites. Scaling (5) to this cube and letting \(T\) tend to infinity gives (6).

In the other direction fix a finite prototype on \(I\) with \(k\) sites and normalized cost at most \((1+\delta)Z\). In the interpolation case its hull contains \(I\) by finiteness of the integral and closedness. Cover \(J\) by the meeting grid cubes of side

\[
a=(1+\delta)(k|J|/m)^{1/d}.
\]

Their count is \(|J|/a^d+O((\operatorname{diam}J/a)^{d-1}+1)\), uniformly in the stated class by bounding the volume of a boundary layer. Thus their prototypes use at most \(m\) sites in total for large \(m\). Use each copy only on its own cube. Adding the integrals on those full cubes gives an upper bound of

\[
(1+o(1))(1+\delta)^3 Z |J|^{1+2/d}m^{-2/d}.
\]

Choose \(\delta\) small and then \(m\) large. Each prototype is finite, proving the distance assertion. \(\square\)

The two constants differ even for curves. In dimension one the minimum integral on a unit interval for nearest sites is \(1/(24m^2)\) with \(m\) equally spaced midpoints. The interpolation gap integrated over an interval of length \(a\) is \(a^3/12\). End sites outside \(I\) may be moved to the endpoints, reducing that gap, so \(Z^{\mathrm{in}}=1/12\) and \(Z^{\mathrm{out}}=1/24\) for \(d=1\).

\section*{3 Radial coordinates and curvature}\label{radial-coordinates-and-curvature}

Translate the body and weight together so that \(0\in\operatorname{int}K\). For any convex body \(C\) containing zero in its interior, let \(\gamma_C\) be its gauge. Thus \(\gamma_C\) is the support function of

\[
C^\circ=\{y:y\cdot x\le1\text{ for all }x\in C\}.
\]

Partition the directions according to which signed coordinate is largest in absolute value, resolving ties arbitrarily. Up to signed coordinate permutations there is one chart

\[
D=[-1,1]^d,\qquad a(t)=(t,1),\qquad u(t)=\gamma_K(a(t)).
\]

The chart interiors are disjoint in direction. The function \(u\) extends to a globally Lipschitz convex function on \(\mathbb R^d\), bounded below by a positive constant on \(D\). The boundary of \(K\) on the rays of this chart is \(x(t)=a(t)/u(t)\).

If \(P\) contains zero in its interior, write \(v(t)=\gamma_P(a(t))\). The inclusions in (1) correspond respectively to \(v\ge u\) and \(v\le u\). In coordinates \(r a(t)\) the volume element is \(r^d\,dr\,dt\). Consequently, for \(P\) tending to \(K\) in Hausdorff distance, uniformly over such approximants,

\[
\begin{aligned}
 V_\psi(K\triangle P)
 &= (1+o(1))\sum_{\mathrm{charts}}\int_D w(t)|v(t)-u(t)|\,dt,\\
 w(t)&=\psi(x(t)) u(t)^{-d-2}.
\end{aligned}
\tag{7}
\]

This follows by integrating between \(1/u\) and \(1/v\). Both radii are bounded above and away from zero, the gauges converge uniformly on the boxes, and the density is continuous and strictly positive on a neighborhood of the boundary. The assertion denotes two multiplicative inequalities, including zero errors.

For use in the lower bound, convergence of weighted symmetric difference to zero already implies Hausdorff convergence in the two classes. For an inner polytope a support deficit bounded below cuts off a cap of uniformly positive volume. Take the convex hull of a supporting point of \(K\) and a fixed inball. This cap bound also implies that inner approximants contain a common ball about zero eventually. For the outer case, a point at distance at least \(r>0\) from \(K\) can be shortened along the projection segment to distance \(r\). In the cone from that point to the fixed inball, a uniformly positive fraction lies beyond the supporting plane at its projection. All the indicated caps or truncated cones are in a fixed bounded set, where \(\psi\) has positive minimum.

\textbf{Curvature in a chart.} Let \(A(t)=D^2u(t)\) be the Hessian in the Alexandrov expansion, defined almost everywhere by the second differentiability theorem for convex functions. The equation needed below is

\[
\mathcal{A}_\psi(K)=
 \sum_{\mathrm{charts}}\int_D
 w(t)^\alpha\bigl(\det A(t)\bigr)^{1/(d+2)}\,dt.
\tag{8}
\]

To verify it, write \(p=(\nabla u,u-t\cdot\nabla u)\) at a twice differentiable point. Then \(p\cdot x=1\) and \(p\) annihilates each tangent column of \(x(t)\). The absolute determinant of these columns with \(x\) is \(u^{-d-1}\). Thus the surface Jacobian is \(J=|p|u^{-d-1}\). The positive second fundamental form in these coordinates is \(A/(u|p|)\). Indeed contracting the quadratic expansion of \(a(t+s)/u(t+s)\) against the fixed unit normal \(p/|p|\) cancels both the linear term and the squared first derivative. The remaining height below the tangent plane is

\[
\frac{s^T A s}{2u|p|}+o(|s|^2).
\]

Projection to the tangent plane has invertible linear part of absolute determinant \(J\). The boundary is locally a graph there by the unique outer normal and the inball. Replacing the projected coordinate by its invertible linear part changes this quadratic height only by \(o(|s|^2)\). This is precisely the generalized curvature convention, giving

\[
\kappa_K(x(t))=\det A(t)\left(\frac{u(t)}{|p|}\right)^{d+2}.
\]

The parametrization is bi-Lipschitz on each box, with inverse given by coordinate ratios. The surface area formula now gives (8). Chart boundaries have surface measure zero.

The integral is finite. For instance, on countably many compact subsets covering almost all twice differentiability points, the Hessians are bounded and the Taylor expansions uniform. On each such set the gradient is Lipschitz, as is also seen from (10) below. At points of positive definite Hessian it is injective even across the subsets, since equal gradients would give an affine segment. The Lipschitz area formula on disjoint pieces therefore bounds \(\int_D\det A\) by the volume of a fixed gradient ball. At density points of each piece its derivative is given by the gradient expansion (10). This proves the claimed integrability by Hölder\textquotesingle s inequality.

\section*{4 A uniform comparison and a local comparison}\label{a-uniform-comparison-and-a-local-comparison}

\textbf{Lemma 3.} For every fixed \(\eta>0\) and all large \(N\) there are at most \(\eta N\) supporting point-normal pairs of \(K\) whose points have an inner convex hull and whose supporting halfspaces have an outer intersection, both at Hausdorff distance at most \(C_{K,\eta}N^{-2/d}\) from \(K\).

\textbf{Proof.} This is the usual projection construction for the uniform approximation rate. Choose a sphere of radius \(R\) about zero with \(\sigma=R-\max_{x\in K}|x|>0\). For a point \(z\) on the sphere set

\[
x=\mathrm{proj}_K z,\qquad r=|z-x|,\qquad n=(z-x)/r .
\]

Every point-normal pair occurs by continuing the corresponding ray to the sphere. For another pair indexed by a prime put \(a=n\cdot(x-x')\), \(b=n'\cdot(x'-x)\). They are nonnegative, and

\[
\sigma(a+b)\le ra+r'b
  =(x-x')\cdot(z-z')-|x-x'|^2
  \le |z-z'|^2/4 .
\tag{9}
\]

Both \(x,n\) are Lipschitz functions of \(z\), by nonexpansiveness of projection and the positive lower bound on \(r\). A net of mesh \(T N^{-1/d}\) on this sphere costs at most \(C_R T^{-d}N\) points for large \(N\), by fixed Lipschitz charts. Choose \(T\) large enough in terms of \(\eta\). The first slack gives the inner estimate in every support direction. For a point \(y\) of the outer intersection outside \(K\), let \(x\) be its projection and \(n=(y-x)/|y-x|\). Use the net point near the index of this pair. Then \(n\cdot n'\ge1/2\) eventually and \(|y-x|(n\cdot n')\le b\). This proves the outer estimate, including boundedness. \(\square\)

The rate in Lemma 3 goes back to the classical polytope approximation results of Dudley and Bronshtein--Ivanov. We will call the extra points or halfspaces the auxiliary list. Adding them to a one-sided competitor can only improve its error. The uniform error constant may diverge as \(\eta\) decreases. In all applications \(\eta\) is fixed while \(N\) tends to infinity.

\textbf{Regular compact subsets.} Choose in each chart a compact set \(F\) of interior points of second differentiability such that \(A\) is continuous there and

\[
\left|u(t+s)-u(t)-\nabla u(t)\cdot s-\tfrac12s^T A(t)s\right|
 \le \omega(|s|)|s|^2,\quad t\in F,
\]

where \(\omega(r)\to0\) as \(r\downarrow0\). One may capture all but arbitrarily small Lebesgue measure by such sets, by Lusin, Egorov and inner regularity. Suprema in the Taylor remainder can use a countable dense set of nonzero increments. For the upper bound we retain points with \(\det A=0\). For the lower bound we use compact subsets on which \(A\) is uniformly positive definite, exhausting the nonzero part of (8).

At each \(t\in F\) Taylor expansion also gives

\[
p_b=\nabla u(t)+A(t)(b-t)+o(|b-t|)
 \quad\text{for all }p_b\in\partial u(b)
\tag{10}
\]

uniformly as \(b\to t\). Indeed test the subgradient inequalities at \(b\) with increments \(\pm \lambda |b-t|e_j\). After dividing the error by \(|b-t|\), the bound is \(O(\lambda+\omega(2|b-t|)/\lambda)\) with a nondecreasing remainder modulus. One may first fix \(\lambda\) and then let it decrease.

Put \(h=N^{-1/d}\). Choose a common grid size \(\ell\) in all charts with \(\ell\to0\), \(\ell/h\to\infty\) sufficiently slowly. Select each closed grid cube \(C_i\) of side \(\ell\) meeting the corresponding \(F\), and choose an anchor \(t_i\in C_i\cap F\). Interiors are disjoint and the selected cubes stay in their chart interiors. Let \(T_i\) be the Taylor polynomial at \(t_i\), \(A_i=A(t_i)\), \(w_i=w(t_i)\). Uniformly for \(|b-t_i|\le10\sqrt d\,\ell\) we may arrange

\[
|u(b)-T_i(b)|=o(h^2),\qquad
 \sup_{p_b\in\partial u(b)}|p_b-\nabla T_i(b)|=o(h).
\tag{11}
\]

For each fixed integer \(k\) both claims hold with \(\ell=kh\) by the preceding estimates. Increase \(k\) by one only after both normalized errors are below \(1/k\) and \(kh<1/k\). This diagonal choice does not impose a rate of Taylor convergence on \(K\).

Finally for any continuous function \(b\) on these compact sets,

\[
\sum_i \ell^d b(t_i)\ \longrightarrow\ \sum_{\mathrm{charts}}\int_F b(t)\,dt .
\tag{12}
\]

The union covers \(F\) and is contained in its shrinking neighborhood. Use uniform continuity on \(F\) and boundedness of the sampled values off \(F\). Neither a Jordan boundary nor nonempty interior is required of \(F\).

\section*{5 Lower bound and the use of each label only once}\label{lower-bound-and-the-use-of-each-label-only-once}

Fix \(\eta\in(0,1/4)\). Lemma 3 with all \(N\) labels gives errors of order \(O_K(N^{-2/d})\), by the common inball and (7). Thus it suffices to treat sequences whose losses tend to zero. Replace each inner competitor by the hull of its vertices with the auxiliary points of Lemma 3, or each outer competitor by its intersection with the auxiliary halfspaces. Tighten any original outer inequalities to support \(K\). Write \(P\) for the resulting competitor. It has at most \((1+\eta)N\) generating labels, including redundant ones, and its gauge \(v\) satisfies

\[
\|u-v\|_{\infty,D}\le C_{K,\eta}h^2
\tag{13}
\]

on every chart. To see the gauge estimate, bound \(P\) between concentric dilates \((1\pm C h^2)K\) by the inball and the Hausdorff estimate. All these operations preserve the side condition and decrease the loss weakly.

Choose the compact sets for the lower bound as in Section 4, with \(A_i\ge cI_d\), \(c>0\). Fix \(0<\theta<1/4\). Inside each selected cube take the concentric core \(C_i'\) of side \((1-2\theta)\ell\). The following count concerns the original labels of the augmented list, with one label for each vertex in the inner problem or supporting halfspace in the outer problem.

\subsection*{5.1 Inner polytopes}\label{inner-polytopes}

In this case \(P^\circ\) is defined by the inequalities \(z\cdot y_j\le1\) indexed by the generating points \(y_j\) of \(P\). The gauge \(v\) is its support function restricted to the chart. Fix \(t\in C_i'\) and let \(z\in P^\circ\) maximize \(a(t)\cdot z\). Write \(a(t)\) as a nonnegative linear combination of active normals \(y_j\). Indeed, if the vector lay outside their closed polyhedral cone, a separating direction would move \(z\) a little while preserving feasibility and increasing the objective.

Every such active \(y_j\) points in a direction of this same chart and has a representation

\[
y_j=\frac{a(b_j)}{v(b_j)},\qquad |b_j-t|\le C h .
\tag{14}
\]

For the direction assertion, \(z\) supports \(P^\circ\) in both the directions of \(a(t)\) and of \(y_j\). These cannot be opposite, since both scalar products are positive. Directions on the shorter great-circle arc are also supported at \(z\). In the chart, up to exit from its box, the arc is a line segment in \(t\) coordinates, and \(v\) is affine on it. If this segment reached distance \(D_0h\) from \(t\), its two endpoints and midpoint would be in the region of (11) for large \(N\). The average of the endpoint values of \(T_i\) minus its midpoint value is at least \(cD_0^2h^2/8\). By (11) and (13) this contradicts affinity of \(v\) for a fixed sufficiently large \(D_0\). An arc leaving the chart would have to reach this distance, since the core is at least \(\theta\ell\) from the boundary. Quantitatively, on a segment of length \(r\) with \(|v-T_i|\le E\) at the two ends and midpoint, affinity gives \(cr^2/8\le 2E\). Since \(E\le C h^2+o(h^2)\), choosing \(cD_0^2>16(C+1)\) excludes \(r=D_0h\) for large \(N\). This proves the direction estimate. Active equality \(z\cdot y_j=1\) gives the magnitude in (14).

Taking last coordinates in the conic combination, after normalizing the generators to \(a(b_j)\), gives weights with

\[
\theta_j\ge0,\quad\sum_j\theta_j=1,\quad
 t=\sum_j\theta_j b_j,\quad v(t)=\sum_j\theta_j v(b_j).
\tag{15}
\]

No lower bound on any positive \(\theta_j\) was used to obtain (14). Because \(v(b_j)\ge u(b_j)\), subtracting \(u(t)\) in (15) and applying (11) gives

\[
v(t)-u(t)\ \ge\
 \tfrac12\sum_j \theta_j |A_i^{1/2}(t-b_j)|^2-o(h^2).
\tag{16}
\]

The Taylor error is uniform even if the maximizing face has many vertices, since the weights sum to one. Each label used in the core has direction coordinate strictly in \(C_i\). It cannot occur in another core, including one in a different chart.

\subsection*{5.2 Outer polytopes}\label{outer-polytopes}

Write the defining halfspaces of \(P\) as \(x\cdot z_j\le1\) with \(z_j\in K^\circ\). On a chart \(v\) is the maximum of the affine functions \(l_j(t)=z_j\cdot a(t)\), all bounded above by \(u\). For any \(l_j\) active at a core point \(t\), testing \(l_j\le u\) at \(t\pm h e_k\) and using (11), (13) gives

\[
|\nabla l_j-\nabla T_i(t)|\le C h .
\]

Let \(b_j\) solve \(\nabla T_i(b_j)=\nabla l_j\). Then \(|t-b_j|\le C h\), so \(b_j\) lies in \(C_i\). At that point \(l_j(b_j)\le u(b_j)\), hence

\[
u(t)-v(t)\ \ge\
 \tfrac12 |A_i^{1/2}(t-b_j)|^2-o(h^2).
\tag{17}
\]

The same label cannot be active on another core. Indeed it would make \(v\) affine along the great-circle arc between the two directions, expressed in the first chart as above. The midpoint contradiction applies without change. Thus the local center \(b_j\) in (17), even though defined via \(T_i\), is attached to at most one core.

\subsection*{5.3 Adding the local inequalities}\label{adding-the-local-inequalities}

Let \(m_i\) be the number of labels used on \(C_i'\). In the inner case we can use all labels active at some maximizer for some core direction. We have \(\sum m_i\le(1+\eta)N\). The estimates (16) and (17) dominate the corresponding model (4) in the variable \(A_i^{1/2} t\), up to a uniform \(o(h^2)\). By (6), the frozen lower bound for the weighted integral on one core is

\[
Z w_i\,(\det A_i)^{1/d}|C_i'|^{1+2/d}m_i^{-2/d}.
\]

The determinant factor is the volume change raised to \(1+2/d\), divided by the same volume change. Replacing \(w\) by \(w_i\) costs \(o(h^2)\) in total, by (13) and continuity. Apply

\[
\sum_i B_i a_i^{1+2/d}m_i^{-2/d}\ \ge\
 \left(\sum_i m_i\right)^{-2/d}
 \left(\sum_i B_i^\alpha a_i\right)^{1/\alpha},
\tag{18}
\]

which is Hölder\textquotesingle s inequality. Now (7) and (12) show that the normalized liminf is at least

\[
Z(1+\eta)^{-2/d}
 \left((1-2\theta)^d\sum_{\mathrm{charts}}
 \int_F w^\alpha(\det A)^{1/(d+2)}\right)^{1/\alpha}.
\]

Let the compact sets exhaust the integral in (8), and let \(\theta,\eta\) decrease to zero. This proves the required lower bound with \(Z\) as in (5).

\section*{6 Upper bound with possibly singular Hessian}\label{upper-bound-with-possibly-singular-hessian}

Fix \(\eta\in(0,1/4)\) and use the auxiliary list of at most \(\eta N\) labels. On every chart (13) will hold throughout, irrespective of how many further valid points or supporting halfspaces are used. Select regular compact sets as in Section 4 so that the sum of the Lebesgue measures of their complements in the boxes is at most \(\delta\). This time no rank condition is imposed. Take \(\varepsilon>0\) and write

\[
B_i=A_i+\varepsilon I_d,\qquad
 b_i=w_i^\alpha(\det B_i)^{1/(d+2)},\qquad
 S_N=\sum_i b_i\ell^d .
\]

At fixed compact sets and \(\varepsilon\), the \(B_i\) are in a compact positive definite range. All \(b_i\) are uniformly positive and bounded. Choose \(\delta\) small enough to retain positive measure and put

\[
m_i=\left\lfloor (1-2\eta)N\, b_i\ell^d/S_N\right\rfloor .
\tag{19}
\]

Each \(m_i\) tends to infinity uniformly since \(N\ell^d\to\infty\). The entire list respects the budget. The matrices \(B_i\) are used for sizing and estimating the local errors. Every actual sample will be taken from the given body \(K\).

Apply the upper construction of Lemma 2 in \(B_i^{1/2}C_i\) with \(m_i\) sites, tolerance \(\xi>0\), and map the sites back to coordinates \(b\). For each \(t\in C_i\), the local sample or convex combination prescribed by that construction uses only \(|b-t|\le C h\) by (19). Sites just outside the cube present no difficulty in (11).

In the inner case take the radial points \(a(b)/u(b)\) of \(K\). For every combination with barycenter \(t\) the gauge of their hull augmented by the other points satisfies

\[
v(t)\le\sum_b\theta_b u(b).
\]

Indeed \(a(t)\) is a nonnegative combination of the radial points with coefficients \(\theta_b u(b)\). Thus by (11)

\[
0\le v(t)-u(t)\le
 \tfrac12\sum_b\theta_b|B_i^{1/2}(b-t)|^2+o(h^2).
\tag{20}
\]

Replacing \(A_i\) by \(B_i\) only increases the right-hand side. In the outer case choose any maximizer \(z_b\in K^\circ\) satisfying \(z_b\cdot a(b)=u(b)\), and the supporting inequality \(x\cdot z_b\le1\). In chart coordinates \(z_b\cdot a(t)\) is a supporting affine function of \(u\) at \(b\). The gradient estimate in (11) and \(|b-t|\le C h\) give

\[
0\le u(t)-v(t)\le
 \tfrac12 |B_i^{1/2}(t-b)|^2+o(h^2).
\tag{21}
\]

All labels, over every chart, may be used together. Adding valid labels only reduces the indicated errors.

Multiplying by the weights and integrating, the selected cubes contribute at most

\[
(1+\xi) Z\sum_i w_i(\det B_i)^{1/d}\ell^{d+2}m_i^{-2/d}
 +o(h^2).
\]

After multiplying by \(N^{2/d}\), the sum with its prefactor tends to

\[
(1+\xi)Z(1-2\eta)^{-2/d}
 \left(\sum_{\mathrm{charts}}
 \int_F w^\alpha\det(A+\varepsilon I_d)^{1/(d+2)}
 \right)^{1/\alpha}.
\tag{22}
\]

Indeed the rounding in (19) has uniformly vanishing relative error, giving equality asymptotically in (18), and (12) applies. Off these cubes the normalized contribution is at most \(C_{K,\eta,\psi}\delta\) by (13). Crucially this last constant is independent of the compact sets and \(\varepsilon\).

First take \(N\to\infty\), then \(\varepsilon\downarrow0\) on the fixed compact sets. Bounded convergence there turns the integral in (22) into at most \(\mathcal{A}_\psi(K)\). Now take \(\delta\downarrow0\) at fixed \(\eta\), and finally \(\xi,\eta\downarrow0\). This proves the upper bound even when the curvature integral is zero.

\textbf{Calibration.} For the unit Euclidean ball with \(\psi=1\), the integral in (2) is its surface area. The classical smooth formula has multipliers \(\operatorname{del}_d/2\) for the inner problem and \(\operatorname{div}_d/2\) for the outer problem, with exactly the same area power. See \href{https://arxiv.org/pdf/1905.08862\#page=9}{Besau, Hoehner and Kur, (19)} and \href{https://arxiv.org/pdf/1905.08862\#page=28}{Theorem 20}. Uniqueness of the two limits now identifies \(Z^{\mathrm{in}}\) and \(Z^{\mathrm{out}}\) with these respective multipliers. This proves Theorem 1. \(\square\)

\begingroup\small\section*{Sources and scope}\label{sources-and-scope}

The conjecture concerns (3) with inscribed polytopes and constant density. All limits are for a fixed body. We make no claim about a prescribed number of flags or intermediate faces.

\begin{itemize}
\tightlist
\item
  M. Ludwig, \href{https://doi.org/10.1007/BF02940864}{A characterization of affine length and asymptotic approximation of convex discs},
  \emph{Abh. Math. Sem. Univ. Hamburg} \textbf{69} (1999), 75--88, Theorems 4 and 5.
\item
  J. Prochno, C. Schütt and E. M. Werner, \href{https://arxiv.org/abs/2111.07306}{Best and random approximation of a convex body by a polytope}, Section 3, in particular Theorem 3.2 and the paragraph after (3.7).
\item
  K. Böröczky Jr., \href{https://doi.org/10.1006/aima.1999.1904}{Approximation of general smooth convex bodies}, \emph{Advances in Mathematics} \textbf{153} (2000), 325--341. For the scope of its extension from positive curvature to \(C^2\) see the author\textquotesingle s \href{https://users.renyi.hu/~carlos/ober2006.pdf\#page=3}{survey}.
\item
  F. Besau, S. Hoehner and G. Kur, \href{https://arxiv.org/abs/1905.08862}{Intrinsic and dual volume deviations of convex bodies and polytopes}. Equation (19) and Theorem 20 fix the smooth normalization used here.
\item
  S. Glasauer and P. M. Gruber, \href{https://www.tha.de/~glasauer/publ/glasgrub.pdf\#page=2}{Asymptotic estimates for best and stepwise approximation of convex bodies III}, \emph{Forum Mathematicum} \textbf{9} (1997), 383--404. Theorem 1 gives the related mean-width constants. Their order reverses under the radial gauge calculation.
\item
  G. Pagès and B. Wilbertz, \href{https://arxiv.org/abs/1012.3441}{Sharp rate for the dual quantization problem}, Theorem 2. Formula (4) uses the local squared-error barycentric problem.
\item
  The uniform comparison in Lemma 3 is included with proof. For background on uniform rates, see A. Barvinok, \href{https://arxiv.org/abs/1206.3993}{Thrifty approximations of convex bodies by polytopes}, and the sources cited there.
\end{itemize}

\section*{Verification and provenance}
The file \texttt{FiniteModels.lean} treats finite integer models, including the
tangent and barycentric identities. In \texttt{Localization.lean},
\texttt{Localization.distance\_bound} gives \(cr^2\le16E\) for the three
samples above. The theorem \texttt{Localization.label\_budget} sums the
counts under the separation and shared-segment hypotheses. The chart
geometry that supplies these hypotheses, the integral estimates and the
limiting argument are outside this verification.

This version focuses on Theorem 1 of the
\href{https://github.com/jiaruiz077-cloud/F06-math-/blob/a6778b69da1f477ab410123d702851d3b148f510/13-Best-Volume-Approximation-of-Arbitrary-Convex-Bodies.pdf}{earlier preprint}.
Generative AI contributed substantially to the mathematics and manuscript. OpenAI Codex prepared this revision and the Lean localization argument. Selected finite integer identities are adapted from a Gemini-assisted Lean development. No human verification or peer review is claimed.

\endgroup\end{document}